\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,bookmarks=true,bookmarksnumbered=true]{hyperref}

\allowdisplaybreaks[4]
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\dd}{\mathop{}\mathopen{}d}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\Ga}{\Gamma}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Hom}{Hom}

\hypersetup{
  pdftitle={A conditional spectral realization of Deninger's cohomology},
  pdfauthor={Zeng Chunping},
  pdfsubject={Arithmetic geometry and analytic number theory},
  pdfkeywords={Deninger cohomology, explicit formula, regularized determinant, spectral realization}
}

\begin{document}

\title[A conditional spectral realization of Deninger's cohomology]{A conditional spectral realization of Deninger's cohomology}
\author{Zeng Chunping}
\date{January 1, 2027}

\begin{abstract}
Let $\Lambda$ be an admissible self-dual completed $L$-function, including the logarithmic vertical growth bound for its archimedean logarithmic derivative stated in Definition~\ref{def:admissible}, and let $(H)$ be the assertion that every nontrivial zero of $\Lambda$ lies on the line $\operatorname{Re}s=\tfrac12$.  Under $(H)$, a Hilbert space is constructed on the zero ordinates, with independent coordinate copies encoding their multiplicities.  This space carries a unitary flow, a Tate-weighted real action, a reflected bilinear Poincar\'e pairing, and an antilinear Hodge involution.  The associated Deninger form is the ambient inner product and is strictly positive definite.  The centered infinitesimal generator is skew-adjoint.  Its spectral measure at a vector $z$ is the finite measure $\mu_z$ determined by the squared coordinates of $z$; this is distinguished from the multiplicity-counting measure $\mu=\sum_{\gamma}m_{\gamma}\delta_{\gamma}$ used in the explicit formula.

In the arithmetic-curve case, a genus-two canonical product over the spectrum represents $\Lambda$ after multiplication by the prescribed polar divisor and a nonvanishing exponential quadratic factor.  The logarithmic derivative determines the linear and quadratic coefficients in that factor, but neither the functional equation nor the logarithmic derivative determines the multiplicative normalization.  The Guinand--Weil explicit formula is then expressed as a Newton-potential identity with the normalization $H''=\widehat{\mu}$, where $\mu=\sum_{\gamma}m_{\gamma}\delta_{\gamma}$.  Four algebraic two-term complexes are compared by explicit quasi-isomorphisms.  A suspension model on the dual of the discrete group generated by the zero ordinates gives a unitary equivalence of the isotypical spectral realizations; its first reduced leafwise de Rham cohomology vanishes, and no identification with that leafwise cohomology is asserted.  Finally, $(H)$ is proved equivalent to skew-adjointness of the centered generator, to unitarity of its flow, and to positive definiteness of all diagonal matrix coefficients.  The construction is therefore conditional and does not prove the critical-line hypothesis.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

The Hilbert--P\'olya strategy seeks a self-adjoint operator whose spectrum consists of the ordinates of the nontrivial zeros of the Riemann zeta function.  Deninger's program reformulates this strategy in cohomological terms \cite{Deninger1,Deninger2,Deninger3,Deninger4}.  For an arithmetic scheme of dimension $d$, the conjectural formalism postulates graded complex Fr\'echet cohomology spaces, a real flow with infinitesimal generator $\theta$, a Poincar\'e pairing, and an antilinear Hodge operator.  The associated form is
\begin{equation}\label{eq:deninger-form-intro}
(f,f')=\tr(f\cup *f'),
\end{equation}
and the conjectural determinant formula has the shape
\begin{equation}\label{eq:det-formula-intro}
\zeta_X(s)=\prod_{\nu=0}^{2d}
\operatorname*{det}_{\infty}\!\left(
\frac{s\operatorname{id}-\theta}{2\pi}\middle|H^{\nu}
\right)^{(-1)^{\nu+1}} .
\end{equation}
Background on the critical-line problem and related spectral approaches is contained in \cite{Conrey,Cartier,Connes}.

The reverse, conditional direction is studied here.  The critical-line hypothesis is imposed at the outset, and the zero datum itself is used to construct the carrier and the operator.  Multiplicity is encoded by the index set
\[
\cI=\{(\gamma,j):\gamma\in\Ga,\ 1\le j\le m_{\gamma}\},
\]
so that every zero ordinate occurs in exactly $m_{\gamma}$ independent copies.  On $\ell^2(\cI)$, the centered generator is diagonal with entries $-i\gamma$.  The reflected pairing and the Hodge involution are defined by the symmetry $\gamma\mapsto-\gamma$.  Their composition gives the usual Hermitian inner product.

The pairing is a bilinear Poincar\'e pairing between complementary degrees, not a graded-commutative cup-product algebra.  This distinction is required by symmetry: interchange of the two paired factors preserves the pairing, whereas a graded cup product in odd degree would introduce a sign.

The determinant construction uses the middle-degree generator in the case $d=1$.  Its canonical product has precisely the nontrivial zeros of $\Lambda$.  Hadamard factorization therefore gives an exact identity with a polar divisor and an exponential factor $e^{a+bs+cs^2}$.  The coefficients $b$ and $c$ are determined by the logarithmic derivative of $\Lambda$.  The constant $e^a$ is not determined by that derivative, and multiplication of $\Lambda$ by a nonzero constant preserves both its logarithmic derivative and its self-dual functional equation.  Accordingly, no uniqueness assertion is made for the multiplicative normalization.

The explicit formula also yields a Newton potential $H$ for the zero measure.  Since both ordinates $\gamma$ and $-\gamma$ occur in the defining sum, differentiation gives the full identity
\[
H''=\sum_{\gamma\in\Ga}m_{\gamma}e^{-i\gamma x}
=\widehat{\mu}
\]
in the sense of distributions, without an additional factor of $1/2$.  A Laplace-transform identity and a rectangle formula follow from the same normalization.

For the Riemann zeta function, $H$ is Suzuki's function $\Psi=-g$, up to the immaterial reversal of the ordinate-sign convention: Theorem~1.1(2) of \cite{SuzukiZeta} gives the same cosine series, and \cite[Section~3.5]{SuzukiZeta} gives $\Psi''=W$ distributionally.  Theorem~\ref{thm:newton} places this relation in the admissible self-dual setting and supplies the explicitly normalized Laplace and rectangle forms.  Suzuki's zero-free formula for $\Psi$ and the positivity criteria for the screw function are separate results not used in the proof.  For the extended Selberg class, \cite[eqs.~(1.1) and~(3.2)]{SuzukiSelberg} defines a generally complex $g_F$ with a linear term and a possible central quadratic term.  Under self-duality, reality of the ordinates, and absence of a central zero, the real even part of $-g_F$ agrees with $H$ after the sign convention is reconciled.  The self-dual symmetry $\Ga=-\Ga$ is essential for this identification and is not imposed on every member of the extended Selberg class.

The algebraic trivial model of \cite[Definition~7.5 and Propositions~7.6--7.7]{Dupuy} has an alternating middle-degree pairing, nonzero endpoint spaces, and a critical-line star satisfying $*^2=-1$.  The model here instead uses the symmetric reflected pairing \eqref{eq:poincare-pairing}, an involution with $*^2=+1$, and zero endpoint spaces in the determinant specialization.  Its carrier is the Hilbert completion $\ell^2(\cI)$ of the finite-support spectral module, with the additional nuclear Fr\'echet subspace $\cS$, rather than the algebraic spectral core of that trivial model.  Thus Corollary~\ref{cor:equivalence} is consistent with the objectwise equivalence in \cite[Proposition~7.7(iv)]{Dupuy}, but no isomorphism of full Weil data or cup-product algebras is asserted.

The algebraic comparison concerns four two-term complexes whose cohomology is the finite-support spectral module.  The geometric suspension model serves a different purpose.  Its flow-invariant leaf coordinate can be removed by an explicit conjugation, which proves the vanishing of first leafwise cohomology.  On sections independent of the leaf coordinate, Pontryagin duality nevertheless gives a nonzero diagonal flow whose isotypical part is unitarily equivalent to the zero-built Hilbert space.  These two statements concern different operators and are compatible.

Section~\ref{sec:prelim} fixes the analytic hypotheses and proves the explicit formula.  Section~\ref{sec:main} states the main theorem.  The remaining sections construct the carrier, prove the spectral and determinant identities, establish the Newton and algebraic comparisons, and analyze the suspension model.  Section~\ref{sec:equivalence} records the exact equivalence between the analytic hypothesis and the spectral properties used above.  No assertion about zero spacings, pair correlation, random-matrix statistics, or an independently constructed arithmetic site is made.

\section{Analytic preliminaries}\label{sec:prelim}

\subsection{Admissible completed \texorpdfstring{$L$}{L}-functions}

\begin{definition}[Admissible completed $L$-function]\label{def:admissible}
A meromorphic function $\Lambda$ is called an \emph{admissible self-dual completed $L$-function} when it satisfies the following conditions.
\begin{enumerate}[label=(\roman*)]
\item $\Lambda$ has order $1$ and is holomorphic outside the prescribed polar divisor contained in $\{0,1\}$.
\item There is a constant $\varepsilon$ with $\abs{\varepsilon}=1$ such that
\begin{equation}\label{eq:functional-equation}
\Lambda(s)=\varepsilon\Lambda(1-s).
\end{equation}
\item In $\operatorname{Re}s>1$,
\[
\Lambda(s)=A(s)\prod_pP_p(p^{-s})^{-1},
\]
where the Euler product converges absolutely, $P_p(X)=\prod_j(1-\alpha_{p,j}X)$ is a finite product, and $A$ is the archimedean factor.  The factor $A$ is holomorphic and nonvanishing in $\operatorname{Re}s\ge\tfrac12$.
\item $\Lambda(\tfrac12)\neq0$.
\item For every bounded interval $J\subset[\tfrac12,\infty)$, there is a constant $C_J$ such that
\begin{equation}\label{eq:archimedean-growth}
\left|\frac{A'}{A}(\sigma+it)\right|
\le C_J\log(2+\abs{t})
\qquad(\sigma\in J,\ t\in\RR).
\end{equation}
\end{enumerate}
The set of zeros away from the prescribed points $0,1$ is denoted by $Z$ and is called the set of \emph{nontrivial zeros}; the multiplicity of $\rho\in Z$ is written $m_{\rho}:=\ord_{s=\rho}\Lambda$, so that multiplicities are not duplicated in the underlying set.  The nonvanishing of the Euler product and of $A$ in $\operatorname{Re}s>1$, together with \eqref{eq:functional-equation}, places every such zero in the critical strip $0\le\operatorname{Re}s\le1$.  The logarithmic derivative is written $Q=\Lambda'/\Lambda$.
\end{definition}

Condition (iv) excludes a central zero and is used only where invertibility of the centered generator is required.  The determinant and the pairing constructions remain valid when it fails, as explained in Remark~\ref{rem:central-zero}.  Condition (v) is the standard logarithmic vertical estimate for finite systems of gamma factors and conductor powers, obtained from Stirling's formula.  It makes $\Omega(t)=O(\log(2+\abs{t}))$ and supplies the dominated-convergence estimates used in the proof of Lemma~\ref{lem:explicit}.

For $\rho\in Z$, define
\begin{equation}\label{eq:gamma-definition}
\gamma_{\rho}:=-i\Bigl(\rho-\frac12\Bigr),
\qquad
\rho=\frac12+i\gamma_{\rho}.
\end{equation}
Let $\Ga=\{\gamma_{\rho}:\rho\in Z\}$ be the set of distinct ordinates and let
\[
m_{\gamma}:=\ord_{s=1/2+i\gamma}\Lambda .
\]
Equation~\eqref{eq:functional-equation} gives a multiplicity-preserving bijection $\rho\mapsto1-\rho$ on $Z$.  Since
\begin{equation}\label{eq:reflection}
\gamma_{1-\rho}=-i\Bigl(\frac12-\rho\Bigr)=-\gamma_{\rho},
\end{equation}
the zero datum satisfies
\begin{equation}\label{eq:zero-symmetry}
\Ga=-\Ga,
\qquad
m_{-\gamma}=m_{\gamma}.
\end{equation}

\begin{hypothesis}[Critical-line hypothesis $(H)$]\label{hyp:H}
Every $\rho\in Z$ satisfies $\operatorname{Re}\rho=\tfrac12$; equivalently, $\Ga\subset\RR$.
\end{hypothesis}

\subsection{Zero counting}

Define the positive-ordinate counting function
\begin{equation}\label{eq:counting-definition}
N(T):=\sum_{\begin{subarray}{c}\rho\in Z\\0<\operatorname{Im}\rho\le T\end{subarray}}m_{\rho}.
\end{equation}
Under $(H)$, this becomes
\begin{equation}\label{eq:counting-under-H}
N(T)=\sum_{\begin{subarray}{c}\gamma\in\Ga\\0<\gamma\le T\end{subarray}}m_{\gamma}.
\end{equation}

\begin{lemma}[Zero counting and summability]\label{lem:counting}
The set $\Ga$ has no finite accumulation point.  For fixed admissible $\Lambda$,
\begin{equation}\label{eq:counting-crude}
N(T)=O(T\log T)\qquad(T\ge2).
\end{equation}
For $\Lambda(s)=\pi^{-s/2}\Gamma(s/2)\zeta(s)$, the more precise formula is
\begin{equation}\label{eq:RvM}
N(T)=\frac{T}{2\pi}\log\frac{T}{2\pi}-\frac{T}{2\pi}+O(\log T).
\end{equation}
Consequently, for every $\eta>1$,
\begin{equation}\label{eq:summability}
\sum_{\gamma\in\Ga}m_{\gamma}(1+\abs{\gamma})^{-\eta}<\infty .
\end{equation}
\end{lemma}

\begin{proof}
The affine map $\rho\mapsto-i(\rho-\tfrac12)$ sends discrete zero sets to discrete sets, which proves the first assertion.  The argument principle applied to $\Lambda$, together with the Euler product in a right half-plane, the functional equation, and Stirling's formula for the archimedean factor, gives the standard Riemann--von Mangoldt estimate \eqref{eq:counting-crude}; see \cite[Chapters~5 and~8]{IwaniecKowalski}.

For the completed Riemann zeta function, put
\[
\vartheta(T)=\operatorname{Im}\log\Gamma\Bigl(\frac14+\frac{iT}{2}\Bigr)-\frac{T}{2}\log\pi,
\qquad
S(T)=\frac1\pi\arg\Lambda\Bigl(\frac12+iT\Bigr).
\]
The argument-principle computation in \cite[Chapter~IX]{Titchmarsh} gives
\[
N(T)=\frac{\vartheta(T)}{\pi}+1+S(T),
\qquad S(T)=O(\log T).
\]
Stirling's formula yields
\[
\frac{\vartheta(T)}{\pi}
=\frac{T}{2\pi}\log\frac{T}{2\pi}-\frac{T}{2\pi}-\frac18+O(T^{-1}),
\]
and substitution proves \eqref{eq:RvM}, including the linear term $-T/(2\pi)$.

For the summability assertion, set
\[
N_{\mathrm{sym}}(u):=\sum_{0<\abs{\gamma}\le u}m_{\gamma}=O(u\log u).
\]
There are only finitely many ordinates with $\abs{\gamma}\le1$.  Partial summation and \eqref{eq:counting-crude} give, for $\eta>1$,
\[
\begin{aligned}
\sum_{\abs{\gamma}\ge1}m_{\gamma}\abs{\gamma}^{-\eta}
&=\int_1^{\infty}u^{-\eta}\dd N_{\mathrm{sym}}(u)\\
&=\eta\int_1^{\infty}u^{-\eta-1}N_{\mathrm{sym}}(u)\dd u+O(1)\\
&=O\!\left(\int_1^{\infty}u^{-\eta}\log u\dd u\right)<\infty .
\end{aligned}
\]
Replacing $\abs{\gamma}$ by $1+\abs{\gamma}$ changes only the finite initial sum and the estimate by a bounded factor.
\end{proof}

\begin{remark}[Central zeros]\label{rem:central-zero}
If $\Lambda(\tfrac12)=0$, the ordinate $\gamma=0$ occurs with multiplicity $m_0=\ord_{s=1/2}\Lambda$.  The corresponding summand is fixed by the unitary part of the flow, and the formulas for the pairing, Hodge involution, Newton potential, and canonical product remain valid; the quadratic central term in the Newton potential replaces boundedness by quadratic growth.  In the Newton potential, the summand at $\gamma=0$ is defined by
\[
\lim_{\gamma\to0}\frac{1-\cos(\gamma x)}{\gamma^2}=\frac{x^2}{2}.
\]
Only the algebraic complex having differential $\Theta-w$ requires a modification: $\Theta$ may be replaced by $\theta_1=\tfrac12+\Theta$, whose eigenvalues $1-\rho$ are nonzero because $1\notin Z$ and are therefore invertible on the finite-support module.
\end{remark}

\subsection{The Guinand--Weil explicit formula}

The contour-integral form of the Guinand--Weil formula \cite{Guinand,Weil} is used.  For each local Euler factor, Definition~\ref{def:admissible}(iii) gives
\begin{equation}\label{eq:local-logarithmic-derivative}
-\frac{\dd}{\dd s}\log P_p(p^{-s})
=\sum_{m\ge1}(\log p)c_{p,m}p^{-ms},
\qquad
c_{p,m}=\sum_j\alpha_{p,j}^{m}.
\end{equation}
Define
\begin{equation}\label{eq:prime-weights}
w_{p,m}:=(\log p)c_{p,m}p^{-m/2}
\end{equation}
and the archimedean density
\begin{equation}\label{eq:arch-density}
\Omega(t):=\frac{A'}{A}\Bigl(\frac12+it\Bigr)
+\frac{A'}{A}\Bigl(\frac12-it\Bigr).
\end{equation}
The Fourier normalization throughout is
\begin{equation}\label{eq:fourier-normalization}
\widehat f(u):=\int_{\RR}f(x)e^{-iux}\dd x .
\end{equation}

\begin{lemma}[Explicit formula]\label{lem:explicit}
For every $f\in C_c^{\infty}(\RR)$,
\begin{equation}\label{eq:explicit-formula}
\begin{aligned}
\sum_{\gamma\in\Ga}m_{\gamma}\widehat f(\gamma)
={}&-\sum_{s_0\in\{0,1\}}\ord_{s_0}(\Lambda)\,
\widehat f\!\left(-i\Bigl(s_0-\frac12\Bigr)\right)\\
&+\frac1{2\pi}\int_{\RR}\Omega(t)\widehat f(t)\dd t
-\sum_{p,m\ge1}w_{p,m}\bigl[f(m\log p)+f(-m\log p)\bigr].
\end{aligned}
\end{equation}
All sums and integrals in this identity converge absolutely.  Under $(H)$, the left-hand side is real when $f$ is real-valued.
\end{lemma}

\begin{proof}
Define the entire function
\[
\Phi(s):=\widehat f\!\left(-i\Bigl(s-\frac12\Bigr)\right),
\]
so that $\Phi(\rho)=\widehat f(\gamma_{\rho})$ for $\rho\in Z$.  Integration by parts $N$ times in \eqref{eq:fourier-normalization} shows that, on every fixed vertical strip and for every $N\ge0$,
\begin{equation}\label{eq:vertical-decay}
\abs{\Phi(\sigma+it)}\le C_{N,\sigma,\operatorname{supp}f}(1+\abs{t})^{-N}.
\end{equation}

Choose $a>\tfrac12$ sufficiently close to $\tfrac12$ and $T$ such that the rectangle with vertical sides $\operatorname{Re}s=\tfrac12\pm a$ and horizontal sides $\operatorname{Im}s=\pm T$ contains no zero or pole on its boundary.  The residue of $Q\Phi$ at a zero $\rho$ is $m_{\gamma_\rho}\Phi(\rho)$, while its residue at $s_0\in\{0,1\}$ is $\ord_{s_0}(\Lambda)\Phi(s_0)$.  Hence
\begin{equation}\label{eq:residue-step}
\sum_{\rho}m_{\gamma_\rho}\Phi(\rho)
+\sum_{s_0}\ord_{s_0}(\Lambda)\Phi(s_0)
=\frac1{2\pi i}\oint Q(s)\Phi(s)\dd s .
\end{equation}
The standard logarithmic-derivative bound for an order-one completed $L$-function, together with \eqref{eq:vertical-decay}, shows that the horizontal contributions tend to zero through a suitable sequence $T_k\to\infty$ \cite[Chapter~5]{IwaniecKowalski}.  The zero sum converges absolutely by Lemma~\ref{lem:counting} and the rapid decrease of $\widehat f$.

The upward right vertical side contributes
\[
R_a(T)=\frac1{2\pi}\int_{-T}^{T}
Q\Bigl(\frac12+a+it\Bigr)\widehat f(t-ia)\dd t .
\]
The functional equation gives $Q(s)=-Q(1-s)$ by differentiation.  On the downward left side, the substitutions $s=\tfrac12-a+it$, $Q(\tfrac12-a+it)=-Q(\tfrac12+a-it)$, and $t\mapsto-t$ therefore give
\[
L_a(T)=\frac1{2\pi}\int_{-T}^{T}
Q\Bigl(\frac12+a+it\Bigr)\widehat f(-t+ia)\dd t .
\]
Define $g_a(x)=(f(x)+f(-x))e^{-ax}$.  Direct evaluation of \eqref{eq:fourier-normalization} gives
\begin{equation}\label{eq:g-a-transform}
\widehat g_a(t)=\widehat f(t-ia)+\widehat f(-t+ia).
\end{equation}

In $\operatorname{Re}s>1$, logarithmic differentiation of the Euler product yields
\[
Q(s)=\frac{A'}{A}(s)-\sum_{p,m}(\log p)c_{p,m}p^{-ms}.
\]
Absolute convergence permits termwise integration.  Fourier inversion for $g_a$ then gives
\begin{equation}\label{eq:right-left-evaluated}
\begin{aligned}
R_a(T)+L_a(T)
={}&\frac1{2\pi}\int_{-T}^{T}\frac{A'}{A}\Bigl(\frac12+a+it\Bigr)
\widehat g_a(t)\dd t\\
&-\sum_{p,m}(\log p)c_{p,m}p^{-m(1/2+a)}g_a(-m\log p)+o_{T\to\infty}(1).
\end{aligned}
\end{equation}
The support of $f$ makes the prime-power sum finite, and
\[
p^{-ma}g_a(-m\log p)=f(m\log p)+f(-m\log p).
\]
Thus the prime-power contribution is independent of $a$ and equals the last term in \eqref{eq:explicit-formula}.

For the archimedean term, \eqref{eq:g-a-transform} and the limit $a\downarrow0$ give
\[
\widehat g_a(t)\longrightarrow\widehat f(t)+\widehat f(-t).
\]
To justify convergence of the integrals, fix $0<a_0<1$ such that all contour shifts satisfy $a\le a_0$.  Since $f$ and all its derivatives have fixed compact support, integration by parts gives constants $C_N$, independent of $a\in[0,a_0]$, for which
\[
\abs{\widehat g_a(t)}\le C_N(1+\abs{t})^{-N}.
\]
Condition (v) of Definition~\ref{def:admissible} provides a uniform logarithmic bound for $A'/A$ on the corresponding vertical strip.  Choosing $N=3$ therefore gives an integrable dominant and justifies both dominated convergence as $a\downarrow0$ and absolute convergence of the limiting archimedean integral.  After splitting the resulting integral into two terms and substituting $t\mapsto-t$ in the second, definition~\eqref{eq:arch-density} gives
\[
\frac1{2\pi}\int_{\RR}\frac{A'}{A}\Bigl(\frac12+it\Bigr)
[\widehat f(t)+\widehat f(-t)]\dd t
=\frac1{2\pi}\int_{\RR}\Omega(t)\widehat f(t)\dd t .
\]
Substitution into \eqref{eq:residue-step} proves \eqref{eq:explicit-formula}; the pole term has the minus sign displayed there because the pole residues occur with $\ord_{s_0}(\Lambda)$ on the left of \eqref{eq:residue-step}.

If $f$ is real-valued, then $\widehat f(-u)=\overline{\widehat f(u)}$.  Under $(H)$, every $\gamma$ is real and \eqref{eq:zero-symmetry} pairs the summands at $\gamma$ and $-\gamma$ into $2m_{\gamma}\operatorname{Re}\widehat f(\gamma)$, so the zero sum is real.
\end{proof}

For the completed Riemann zeta function, $\ord_0\Lambda=\ord_1\Lambda=-1$, so the pole contribution is $\widehat f(i/2)+\widehat f(-i/2)$, and
\[
\Omega(t)=\operatorname{Re}\frac{\Gamma'}{\Gamma}\Bigl(\frac14+\frac{it}{2}\Bigr)-\log\pi .
\]

\section{Statement of the main theorem}\label{sec:main}

\begin{theorem}[Main theorem]\label{thm:main}
Let $\Lambda$ be admissible and assume $(H)$.  The zero datum determines the following structures.
\begin{enumerate}[label=(\arabic*)]
\item A graded Hilbert--Fr\'echet carrier on $\cI$, a dense nuclear Fr\'echet subspace, and a real structure compatible with the symmetry $\Ga=-\Ga$ (Section~\ref{sec:carrier}).
\item A strongly continuous Tate-weighted real action.  Its unitary part has generator $\Theta$ with diagonal entries $-i\gamma$, and $\Theta$ is skew-adjoint on its natural domain (Section~\ref{sec:generator}).
\item A flow-equivariant bilinear Poincar\'e pairing and an antilinear involutive Hodge operator.  The Deninger form equals the ambient inner product and satisfies the $\nu$-identity (Section~\ref{sec:pairing}).
\item In the case $d=1$, an exact genus-two determinant identity
\[
\Lambda(s)=e^{a+bs+cs^2}s^{r_0}(s-1)^{r_1}
\operatorname*{det}_{\infty}(s-\theta_1),
\]
where $r_j=\ord_{s=j}\Lambda$.  The same identity holds for the scaled operator $(2\pi)^{-1}\theta_1$ with argument $(2\pi)^{-1}s$ (Section~\ref{sec:determinant}).
\item Positive-definite diagonal matrix coefficients and finite vector spectral measures $\mu_z$ supported on $\Ga$ (Theorem~\ref{thm:bochner}).  The measure $\mu_z$ depends on the squared coordinates of $z$ and is not identified with the multiplicity-counting measure $\mu$ in the next item.
\item A bounded Newton potential $H$ satisfying $H''=\widehat{\mu}$ distributionally, together with the Laplace and rectangle identities of Theorem~\ref{thm:newton}.
\item Explicit quasi-isomorphisms between four algebraic two-term complexes, with common cohomology equal to the finite-support spectral module (Theorem~\ref{thm:derived}).
\item A suspension model whose first reduced leafwise cohomology vanishes and whose zero-isotypical transverse flow is unitarily equivalent to the zero-built flow, with multiplicity $m_{\gamma}$ at the character $\chi_\gamma$ (Theorem~\ref{thm:global-comparison}).
\end{enumerate}
\end{theorem}

The proof is distributed over the sections cited in each item.  The logical status of the hypothesis is made precise by Corollary~\ref{cor:equivalence}.

\section{The zero-built carrier}\label{sec:carrier}

\begin{definition}[Multiplicity index and graded carrier]\label{def:carrier}
Let
\begin{equation}\label{eq:multiplicity-index}
\cI:=\{(\gamma,j):\gamma\in\Ga,\ 1\le j\le m_{\gamma}\}
\end{equation}
and define
\[
\cH:=\ell^2(\cI)
=\left\{z=(z_{\gamma,j}):
\|z\|^2:=\sum_{\gamma\in\Ga}\sum_{j=1}^{m_{\gamma}}
\abs{z_{\gamma,j}}^2<\infty\right\}.
\]
Its inner product, linear in the first variable, is
\begin{equation}\label{eq:inner-product}
\langle z,w\rangle
=\sum_{\gamma\in\Ga}\sum_{j=1}^{m_{\gamma}}
z_{\gamma,j}\overline{w_{\gamma,j}}.
\end{equation}
The vector $e_{\gamma,j}$ denotes the coordinate vector supported at $(\gamma,j)$.  These vectors form an orthonormal basis.

For an integer $k\ge0$, define
\[
p_k(z)^2:=\sum_{\gamma,j}(1+\abs{\gamma})^{2k}\abs{z_{\gamma,j}}^2
\]
and put
\[
\cS:=\{z\in\cH:p_k(z)<\infty\text{ for every }k\ge0\},
\]
with the locally convex topology determined by $(p_k)_{k\ge0}$.  For $d\ge1$, the graded carrier is
\[
\cH^\bullet:=\bigoplus_{\nu=0}^{2d}\cH[\nu],
\]
where $\cH[\nu]$ is a copy of $\cH$ in degree $\nu$.  The determinant model in Section~\ref{sec:determinant} specializes to $d=1$ and retains only the middle summand.
\end{definition}

\begin{lemma}[Hilbert, Fr\'echet, and nuclear properties]\label{lem:carrier-properties}
The space $\cH$ is a complex Hilbert space, $\cS$ is a dense nuclear Fr\'echet subspace, and the inclusion $\cS\hookrightarrow\cH$ is continuous and dense.
\end{lemma}

\begin{proof}
A Cauchy sequence $(z^{(n)})$ in $\cH$ is Cauchy in each coordinate.  Let $z_{\gamma,j}$ be the coordinatewise limit.  For every finite $F\subset\cI$ and every $n$,
\[
\sum_{(\gamma,j)\in F}\abs{z_{\gamma,j}-z_{\gamma,j}^{(n)}}^2
\le\liminf_{m\to\infty}\|z^{(n)}-z^{(m)}\|^2 .
\]
Taking the supremum over $F$ shows that $z-z^{(n)}\in\cH$ and that $z^{(n)}\to z$ in norm.  Thus $\cH$ is complete.

The same argument applied to each weighted norm $p_k$ proves that a sequence Cauchy in every $p_k$ converges in every $p_k$.  Hence $\cS$ is complete.  The countable separating family $(p_k)$ makes it metrizable, so $\cS$ is Fr\'echet.  Since $p_0=\|\cdot\|$, the inclusion into $\cH$ is continuous.  Finitely supported vectors belong to $\cS$ and are dense in $\cH$ by truncation of the square-summable tail; therefore $\cS$ is dense.

For nuclearity, let $\cH_k$ be the completion of $\cS$ for $p_k$.  The natural map $\cH_{k+2}\to\cH_k$ is diagonal in the basis $e_{\gamma,j}$, with diagonal factors $(1+\abs{\gamma})^{-2}$.  Lemma~\ref{lem:counting} gives
\[
\sum_{\gamma,j}(1+\abs{\gamma})^{-2}
=\sum_{\gamma}m_{\gamma}(1+\abs{\gamma})^{-2}<\infty .
\]
The inclusion is therefore trace class, hence nuclear.  Since $k$ is arbitrary, the defining seminorm system satisfies the nuclearity criterion for Fr\'echet spaces \cite{Grothendieck,SchaeferWolff}.
\end{proof}

\begin{definition}[Real structure]\label{def:real-structure}
Define $C:\cH\to\cH$ by
\begin{equation}\label{eq:real-structure}
(Cz)_{\gamma,j}:=\overline{z_{-\gamma,j}} .
\end{equation}
This definition uses the identification of the multiplicity indices at $\gamma$ and $-\gamma$ supplied by $m_{-\gamma}=m_{\gamma}$.
\end{definition}

\begin{lemma}[Properties of the real structure]\label{lem:real-structure}
The map $C$ is antilinear, isometric, and involutive.  It preserves $\cS$ and satisfies
\begin{equation}\label{eq:conjugate-inner-product}
\langle Cz,Cw\rangle=\overline{\langle z,w\rangle}.
\end{equation}
Its fixed space $\cH_{\RR}$ is a real Hilbert space, and
\begin{equation}\label{eq:real-complexification}
\cH=\cH_{\RR}\oplus i\cH_{\RR}.
\end{equation}
\end{lemma}

\begin{proof}
Antilinearity follows from $\overline{\lambda z}=\overline{\lambda}\,\overline{z}$, and $C^2=\operatorname{id}$ follows from two applications of \eqref{eq:real-structure}.  Substitution of $-\gamma$ for $\gamma$ and $m_{-\gamma}=m_{\gamma}$ give
\[
\|Cz\|^2=\sum_{\gamma,j}\abs{z_{-\gamma,j}}^2=\|z\|^2
\]
and
\[
\langle Cz,Cw\rangle
=\sum_{\gamma,j}\overline{z_{-\gamma,j}}\,w_{-\gamma,j}
=\overline{\langle z,w\rangle}.
\]
The same substitution proves $p_k(Cz)=p_k(z)$, so $C$ preserves $\cS$.

For any $z\in\cH$, define
\[
u=\frac{z+Cz}{2},
\qquad
v=\frac{z-Cz}{2i}.
\]
Antilinearity of $C$ gives $Cu=u$ and $Cv=v$, and $z=u+iv$.  If $z=u'+iv'$ is another such decomposition, applying $C$ yields $Cz=u'-iv'$; solving the two equations gives $u'=u$ and $v'=v$.  This proves \eqref{eq:real-complexification}.  The restriction of \eqref{eq:inner-product} to $\cH_{\RR}$ is real-valued by \eqref{eq:conjugate-inner-product}, so $\cH_{\RR}$ is a real Hilbert space.
\end{proof}

\section{The generator and its spectral theory}\label{sec:generator}

Throughout this section, $(H)$ is assumed, so every ordinate $\gamma$ is real.

\begin{definition}[Generator and Tate-weighted flow]\label{def:generator}
Define $\Theta$ on $\cH$ by
\[
(\Theta z)_{\gamma,j}:=-i\gamma z_{\gamma,j},
\]
with domain
\[
D(\Theta):=\left\{z\in\cH:
\sum_{\gamma,j}\gamma^2\abs{z_{\gamma,j}}^2<\infty\right\}.
\]
On $\cH[\nu]$, put
\[
\theta_{\nu}:=\frac{\nu}{2}\operatorname{id}+\Theta .
\]
The unitary-part flow and the Tate-weighted action are
\begin{equation}\label{eq:flow-definition}
(U_tz)_{\gamma,j}:=e^{-i\gamma t}z_{\gamma,j},
\qquad
\varphi_{\nu}^{t*}:=e^{t\nu/2}U_t,
\qquad
\varphi^{t*}:=\bigoplus_{\nu=0}^{2d}\varphi_{\nu}^{t*}.
\end{equation}
\end{definition}

\begin{theorem}[Self-adjoint form and spectrum]\label{thm:spectrum}
The operator $A:=i\Theta$ is self-adjoint on $D(A)=D(\Theta)$, and $\cS$ is a core for $A$.  Equivalently, $\Theta^*=-\Theta$ on $D(\Theta)$.  Moreover,
\begin{equation}\label{eq:spectrum}
\Spec(A)=\Ga,
\qquad
\Spec(\Theta)=-i\Ga,
\qquad
\Spec(\theta_{\nu})=\left\{\frac{\nu}{2}-i\gamma:\gamma\in\Ga\right\}.
\end{equation}
The eigenvalue $\gamma$ of $A$ has multiplicity $m_{\gamma}$.  The operator $A$ has a bounded inverse, and $\Spec(\theta_{\nu})\subset\tfrac{\nu}{2}+i\RR$.
\end{theorem}

\begin{proof}
For $z,w\in D(A)$, reality of $\gamma$ gives
\[
\langle Az,w\rangle
=\sum_{\gamma,j}\gamma z_{\gamma,j}\overline{w_{\gamma,j}}
=\langle z,Aw\rangle .
\]
Thus $A$ is symmetric.  If $w\in D(A^*)$ and $v=A^*w$, then evaluation against $e_{\gamma,j}$ gives
\[
\gamma w_{\gamma,j}
=\langle Ae_{\gamma,j},w\rangle
=\langle e_{\gamma,j},v\rangle
=v_{\gamma,j}.
\]
Consequently $(A^*w)_{\gamma,j}=\gamma w_{\gamma,j}$, and finiteness of $\|w\|^2+\|A^*w\|^2$ is precisely the condition $w\in D(A)$.  Hence $A=A^*$.

For $w\in D(A)$ and $N>0$, define $w^{(N)}$ by retaining only coordinates with $\abs{\gamma}\le N$.  Discreteness of $\Ga$ makes this a finite truncation, so $w^{(N)}\in\cS$.  Dominated convergence gives
\[
\|w-w^{(N)}\|^2+\|Aw-Aw^{(N)}\|^2
=\sum_{\abs{\gamma}>N}\sum_j(1+\gamma^2)\abs{w_{\gamma,j}}^2
\longrightarrow0 .
\]
Thus $\cS$ is a core.  The relation $\Theta=-iA$ then gives $\Theta^*=iA=-\Theta$.

The resolvent equation for $A-\lambda$ is diagonal.  If $\lambda\notin\Ga$, closedness and discreteness of $\Ga$ imply $\operatorname{dist}(\lambda,\Ga)>0$ when $\lambda$ lies in a bounded region, and the diagonal inverse is bounded.  If $\lambda=\gamma\in\Ga$, then $e_{\gamma,1}$ is an eigenvector.  This proves $\Spec(A)=\Ga$, with the stated multiplicities.  Condition (iv) of Definition~\ref{def:admissible} and discreteness imply $\inf_{\gamma\in\Ga}\abs{\gamma}>0$; hence the diagonal operator $(A^{-1}z)_{\gamma,j}=\gamma^{-1}z_{\gamma,j}$ is bounded.  The remaining spectra follow by multiplication by $-i$ and translation by $\nu/2$.
\end{proof}

\begin{theorem}[Stone compatibility and Fr\'echet continuity]\label{thm:stone}
The family $(U_t)_{t\in\RR}$ is a strongly continuous unitary group with generator $\Theta$.  For $z\in\cH$, the limit
\begin{equation}\label{eq:stone-limit}
\lim_{t\to0}\frac{U_tz-z}{t}
\end{equation}
exists if and only if $z\in D(\Theta)$, and in that case it equals $\Theta z$.  Each $U_t$ preserves every $p_k$, restricts to a continuous automorphism of $\cS$, and $\varphi_{\nu}^{t*}$ is strongly continuous with generator $\theta_{\nu}$.
\end{theorem}

\begin{proof}
For real $\gamma$, $\abs{e^{-i\gamma t}}=1$.  Coordinatewise evaluation therefore gives $\|U_tz\|=\|z\|$, $U_0=\operatorname{id}$, and $U_tU_s=U_{t+s}$.

To prove strong continuity, let $\varepsilon>0$ and choose $N$ such that
\[
\sum_{\abs{\gamma}>N}\sum_j\abs{z_{\gamma,j}}^2<\frac{\varepsilon^2}{8}.
\]
The inequality $\abs{e^{-ix}-1}\le\abs{x}$ for real $x$ yields
\[
\begin{aligned}
\|U_tz-z\|^2
&\le t^2\sum_{\abs{\gamma}\le N}\sum_j\gamma^2\abs{z_{\gamma,j}}^2
+4\sum_{\abs{\gamma}>N}\sum_j\abs{z_{\gamma,j}}^2\\
&<t^2\sum_{\abs{\gamma}\le N}\sum_j\gamma^2\abs{z_{\gamma,j}}^2
+\frac{\varepsilon^2}{2}.
\end{aligned}
\]
The right-hand side is smaller than $\varepsilon^2$ for sufficiently small $\abs{t}$.

If $z\in D(\Theta)$, then
\[
\left\|\frac{U_tz-z}{t}-\Theta z\right\|^2
=\sum_{\gamma,j}
\left|\frac{e^{-i\gamma t}-1}{t}+i\gamma\right|^2
\abs{z_{\gamma,j}}^2 .
\]
Taylor expansion at $x=0$ gives
\[
\left|\frac{e^{-ix}-1}{t}+i\frac{x}{t}\right|
=\left|\frac{e^{-ix}-1+ix}{t}\right|
\le \frac{x^2}{2\abs{t}}
\]
for fixed $x$, while $\abs{e^{-ix}-1}\le\abs{x}$ gives the uniform bound
\[
\left|\frac{e^{-ix}-1}{t}+i\frac{x}{t}\right|
\le2\frac{\abs{x}}{\abs{t}} .
\]
After setting $x=\gamma t$, the coordinate multiplier is bounded by $2\abs{\gamma}$ and tends to zero.  Dominated convergence with majorant $4\gamma^2\abs{z_{\gamma,j}}^2$ proves that the limit is $\Theta z$.

Conversely, suppose that \eqref{eq:stone-limit} exists.  Its coordinate at $(\gamma,j)$ must be $-i\gamma z_{\gamma,j}$.  Fatou's lemma applied to the squared norms gives
\[
\sum_{\gamma,j}\gamma^2\abs{z_{\gamma,j}}^2
\le\liminf_{t\to0}\left\|\frac{U_tz-z}{t}\right\|^2<\infty ,
\]
so $z\in D(\Theta)$.  Uniqueness of the generator in Stone's theorem \cite{Stone} identifies this operator with $\Theta$.

The identity $p_k(U_tz)=p_k(z)$ follows from $\abs{e^{-i\gamma t}}=1$.  Hence $U_t$ is an isometry for every seminorm and a continuous automorphism of $\cS$.  Finally,
\[
\frac{\varphi_{\nu}^{t*}z-z}{t}
=e^{t\nu/2}\frac{U_tz-z}{t}
+\frac{e^{t\nu/2}-1}{t}z
\longrightarrow \Theta z+\frac{\nu}{2}z
\]
for $z\in D(\Theta)$, which identifies the generator of $\varphi_{\nu}^{t*}$ as $\theta_{\nu}$.
\end{proof}

\begin{theorem}[Bochner--Herglotz and functional calculus]\label{thm:bochner}
For $z\in\cH$, define $F_z(t):=\langle U_tz,z\rangle$.  Then:
\begin{enumerate}[label=(\roman*)]
\item $F_z(t)=\sum_{\gamma,j}\abs{z_{\gamma,j}}^2e^{-i\gamma t}$, with absolute convergence, $F_z(0)=\|z\|^2$, and $F_z(-t)=\overline{F_z(t)}$;
\item $F_z$ is positive definite: for $t_1,\dots,t_N\in\RR$ and $c_1,\dots,c_N\in\CC$,
\begin{equation}\label{eq:positive-definite}
\sum_{r,s=1}^{N}c_r\overline{c_s}F_z(t_r-t_s)\ge0;
\end{equation}
\item the unique positive finite measure representing $F_z$ is
\begin{equation}\label{eq:spectral-measure-z}
\mu_z:=\sum_{\gamma\in\Ga}
\left(\sum_{j=1}^{m_{\gamma}}\abs{z_{\gamma,j}}^2\right)\delta_{\gamma},
\qquad
F_z(t)=\int_{\RR}e^{-ixt}\dd\mu_z(x);
\end{equation}
\item for bounded Borel $g$, the functional calculus of $A=i\Theta$ is $(g(A)z)_{\gamma,j}=g(\gamma)z_{\gamma,j}$, and $\mu_z$ is its spectral measure at $z$.
\end{enumerate}
The Tate-weighted matrix coefficient is $\langle\varphi_{\nu}^{t*}z,z\rangle=e^{t\nu/2}F_z(t)$; the support of $\mu_z$ is unchanged by this scalar factor.
\end{theorem}

\begin{proof}
Absolute convergence follows from $\sum_{\gamma,j}\abs{z_{\gamma,j}}^2=\|z\|^2$, and the displayed series is obtained by substituting \eqref{eq:flow-definition} into \eqref{eq:inner-product}.  The identities at $t=0$ and at $-t$ follow directly.

For (ii), expansion of the squared modulus gives
\[
\begin{aligned}
\sum_{r,s}c_r\overline{c_s}F_z(t_r-t_s)
&=\sum_{\gamma,j}\abs{z_{\gamma,j}}^2
\sum_{r,s}c_r\overline{c_s}e^{-i\gamma t_r}e^{i\gamma t_s}\\
&=\sum_{\gamma,j}\abs{z_{\gamma,j}}^2
\left|\sum_r c_re^{-i\gamma t_r}\right|^2\ge0 .
\end{aligned}
\]
The measure in \eqref{eq:spectral-measure-z} has total mass $\|z\|^2$ and its Fourier--Stieltjes transform is the series in (i).  Uniqueness follows from the injectivity of the Fourier--Stieltjes transform on finite measures \cite{Bochner,ReedSimon2}.  The diagonal functional calculus and its spectral measures are the multiplication-operator form of the spectral theorem \cite{ReedSimon1}.  The last formula follows from \eqref{eq:flow-definition}.
\end{proof}

\begin{remark}[Vector spectral measures versus zero multiplicities]\label{rem:two-measures}
The measure $\mu_z$ in \eqref{eq:spectral-measure-z} is the spectral measure of $A$ at one vector $z$ and has total mass $\|z\|^2$.  The measure $\mu$ introduced in Definition~\ref{def:newton-distributions} instead assigns mass $m_\gamma$ to $\gamma$ and counts zero multiplicities independently of any vector.  Their precise relation is
\[
\mu_z(B)=\int_B h_z(\gamma)\dd\mu(\gamma),
\qquad
h_z(\gamma):=\frac1{m_\gamma}\sum_{j=1}^{m_\gamma}\abs{z_{\gamma,j}}^2
\]
for Borel $B\subset\RR$.  In general $\mu(\RR)=\sum_{\gamma}m_\gamma$ is infinite, whereas every $\mu_z$ is finite.  The Newton potential below uses $\mu$, not an individual $\mu_z$.
\end{remark}

\section{Poincar\'e pairing, Hodge involution, and trace}\label{sec:pairing}

\begin{definition}[Poincar\'e pairing and trace]\label{def:poincare-pairing}
Let $\tau^d$ be a generator of the Tate object $\CC(-d)$, on which the real action is $c\tau^d\mapsto e^{td}c\tau^d$.  For each $\nu$, define
\begin{equation}\label{eq:poincare-pairing}
B_{\nu}:\cH[\nu]\times\cH[2d-\nu]\longrightarrow\CC(-d),
\qquad
B_{\nu}(f,g):=
\left(\sum_{\gamma,j}f_{\gamma,j}g_{-\gamma,j}\right)\tau^d,
\end{equation}
and define $\tr(c\tau^d):=c$.
\end{definition}

The series in \eqref{eq:poincare-pairing} converges absolutely.  Indeed, Cauchy--Schwarz and \eqref{eq:zero-symmetry} give
\[
\sum_{\gamma,j}\abs{f_{\gamma,j}g_{-\gamma,j}}
\le\left(\sum_{\gamma,j}\abs{f_{\gamma,j}}^2\right)^{1/2}
\left(\sum_{\gamma,j}\abs{g_{-\gamma,j}}^2\right)^{1/2}
=\|f\|\,\|g\|.
\]

\begin{remark}[Symmetry rather than a graded cup product]\label{rem:pairing-symmetry}
After interchanging the complementary degrees, the pairing satisfies
\begin{equation}\label{eq:pairing-symmetry}
B_{2d-\nu}(g,f)=B_{\nu}(f,g),
\end{equation}
because
\[
\sum_{\gamma,j}g_{\gamma,j}f_{-\gamma,j}
=\sum_{\gamma,j}g_{-\gamma,j}f_{\gamma,j}.
\]
Thus $B_{\nu}$ is symmetric under interchange of its two arguments.  It is not asserted to be a graded-commutative cup product on $\cH^\bullet$; in particular, graded commutativity in odd degree would instead require a minus sign.
\end{remark}

\begin{lemma}[Flow equivariance]\label{lem:pairing-equivariance}
For every $t\in\RR$,
\begin{equation}\label{eq:pairing-equivariance}
e^{td}B_{\nu}(f,g)
=B_{\nu}(\varphi_{\nu}^{t*}f,\varphi_{2d-\nu}^{t*}g),
\end{equation}
where the left-hand side is the Tate action on $\CC(-d)$.
\end{lemma}

\begin{proof}
For each coordinate,
\[
(\varphi_{\nu}^{t*}f)_{\gamma,j}
(\varphi_{2d-\nu}^{t*}g)_{-\gamma,j}
=e^{t\nu/2}e^{-i\gamma t}f_{\gamma,j}\,
e^{t(2d-\nu)/2}e^{i\gamma t}g_{-\gamma,j}
=e^{td}f_{\gamma,j}g_{-\gamma,j}.
\]
Summation over $(\gamma,j)$ and \eqref{eq:poincare-pairing} give \eqref{eq:pairing-equivariance}.
\end{proof}

\begin{definition}[Hodge operator and Deninger form]\label{def:hodge}
On the graded carrier, define
\[
*:\cH[\nu]\longrightarrow\cH[2d-\nu],
\qquad *f:=Cf.
\]
For $f,f'\in\cH[\nu]$, define
\begin{equation}\label{eq:deninger-form}
(f,f'):=\tr B_{\nu}(f,*f').
\end{equation}
\end{definition}

\begin{theorem}[Identification and positivity of the Deninger form]\label{thm:deninger-form}
For all $f,f'\in\cH[\nu]$,
\begin{equation}\label{eq:deninger-inner-product}
(f,f')=\langle f,f'\rangle .
\end{equation}
Consequently, the Deninger form is Hermitian and strictly positive definite.
\end{theorem}

\begin{proof}
Definition~\ref{def:real-structure} gives $(*f')_{-\gamma,j}=\overline{f'_{\gamma,j}}$.  Therefore
\[
(f,f')=\sum_{\gamma,j}f_{\gamma,j}(*f')_{-\gamma,j}
=\sum_{\gamma,j}f_{\gamma,j}\overline{f'_{\gamma,j}}
=\langle f,f'\rangle .
\]
If $f\neq0$, some coordinate $f_{\gamma_0,j_0}$ is nonzero, and
\[
(f,f)=\sum_{\gamma,j}\abs{f_{\gamma,j}}^2
\ge\abs{f_{\gamma_0,j_0}}^2>0 .
\]
Hermitian symmetry follows from $\langle f',f\rangle=\overline{\langle f,f'\rangle}$.
\end{proof}

\begin{lemma}[Hodge identities]\label{lem:hodge-identities}
The Hodge operator is antilinear, $*^2=\operatorname{id}$, and
\begin{equation}\label{eq:hodge-isometry}
\langle *f,*g\rangle=\langle g,f\rangle .
\end{equation}
\end{lemma}

\begin{proof}
The first two assertions are restatements of Lemma~\ref{lem:real-structure}.  For the third, \eqref{eq:conjugate-inner-product} and Hermitian symmetry give
\[
\langle *f,*g\rangle=\langle Cf,Cg\rangle
=\overline{\langle f,g\rangle}=\langle g,f\rangle .
\]
\end{proof}

\begin{theorem}[Commutation relations]\label{thm:commutation}
On $D(\Theta)$, the Hodge operator and the generators satisfy
\begin{equation}\label{eq:theta-hodge}
\theta_{2d-\nu}*=*\bigl(d-\nu+\theta_{\nu}\bigr).
\end{equation}
For every $t\in\RR$,
\begin{equation}\label{eq:flow-hodge}
\varphi_{2d-\nu}^{t*}*=e^{t(d-\nu)}*\varphi_{\nu}^{t*}.
\end{equation}
\end{theorem}

\begin{proof}
At the coordinate $(\gamma,j)$,
\[
\begin{aligned}
\bigl(*(d-\nu+\theta_{\nu})f\bigr)_{\gamma,j}
&=\overline{\bigl(d-\nu+\frac{\nu}{2}+i\gamma\bigr)f_{-\gamma,j}}\\
&=\Bigl(d-\frac{\nu}{2}-i\gamma\Bigr)\overline{f_{-\gamma,j}}
=(\theta_{2d-\nu}*f)_{\gamma,j},
\end{aligned}
\]
which proves \eqref{eq:theta-hodge}.  Similarly,
\[
(\varphi_{2d-\nu}^{t*}*f)_{\gamma,j}
=e^{t(d-\nu/2)}e^{-i\gamma t}\overline{f_{-\gamma,j}},
\]
whereas antilinearity gives
\[
(*\varphi_{\nu}^{t*}f)_{\gamma,j}
=e^{t\nu/2}e^{-i\gamma t}\overline{f_{-\gamma,j}}.
\]
Multiplication of the second identity by $e^{t(d-\nu)}$ proves \eqref{eq:flow-hodge}.
\end{proof}

\begin{theorem}[The $\nu$-identity]\label{thm:nu-identity}
For $f,f'\in D(\Theta)\subset\cH[\nu]$,
\begin{equation}\label{eq:nu-identity}
\nu(f,f')=(\theta_{\nu}f,f')+(f,\theta_{\nu}f').
\end{equation}
\end{theorem}

\begin{proof}
Theorem~\ref{thm:spectrum} gives $\langle\Theta f,f'\rangle=-\langle f,\Theta f'\rangle$.  Together with Theorem~\ref{thm:deninger-form} and $\theta_{\nu}=\tfrac{\nu}{2}+\Theta$, this yields
\[
\begin{aligned}
(\theta_{\nu}f,f')+(f,\theta_{\nu}f')
&=\nu\langle f,f'\rangle
+\langle\Theta f,f'\rangle+\langle f,\Theta f'\rangle\\
&=\nu(f,f').
\end{aligned}
\]
\end{proof}

\section{The regularized determinant}\label{sec:determinant}

The factorization results in this section do not require $(H)$.  The hypothesis is used only for the final assertion that the spectrum lies on a vertical line.

\begin{definition}[Genus-two canonical determinant]\label{def:genus-two-determinant}
Let
\[
E_2(v):=(1-v)\exp\Bigl(v+\frac{v^2}{2}\Bigr).
\]
For a diagonal operator with nonzero eigenvalues $\lambda$ of multiplicities $b_{\lambda}$ satisfying $\sum_{\lambda}b_{\lambda}\abs{\lambda}^{-3}<\infty$, define
\begin{equation}\label{eq:canonical-determinant}
\operatorname*{det}_{\infty}(s-\theta)
:=\prod_{\lambda}E_2\Bigl(\frac{s}{\lambda}\Bigr)^{b_{\lambda}}.
\end{equation}
For the middle-degree generator $\theta_1=\tfrac12+\Theta$, the eigenvalue at $(\gamma,j)$ is
\begin{equation}\label{eq:middle-eigenvalue}
\lambda_{\gamma}:=\frac12-i\gamma .
\end{equation}
The associated product is denoted
\begin{equation}\label{eq:middle-product}
D_{\theta_1}(s):=\prod_{\gamma\in\Ga}
E_2\Bigl(\frac{s}{\lambda_{\gamma}}\Bigr)^{m_{\gamma}}.
\end{equation}
\end{definition}

Equation~\eqref{eq:gamma-definition} gives $\lambda_{\gamma}=1-\rho$ for $\rho=\tfrac12+i\gamma$.  Since $Z$ has no accumulation point at $0$ or $1$, $\inf_{\gamma}\abs{\lambda_{\gamma}}>0$.  The boundedness of $0\le\operatorname{Re}\rho\le1$ also gives $\abs{\lambda_{\gamma}}\asymp1+\abs{\gamma}$.

\begin{lemma}[Convergence and order]\label{lem:determinant-convergence}
The product $D_{\theta_1}$ converges absolutely and locally uniformly.  It is an entire function of order at most $2$, and its zeros are precisely $\lambda_{\gamma}$, with multiplicity $m_{\gamma}$.
\end{lemma}

\begin{proof}
Since $\abs{\lambda_{\gamma}}\asymp1+\abs{\gamma}$, Lemma~\ref{lem:counting} gives
\begin{equation}\label{eq:eigenvalue-summability}
\sum_{\gamma}m_{\gamma}\abs{\lambda_{\gamma}}^{-\eta}<\infty
\qquad(\eta>1).
\end{equation}
On $\abs{v}\le\tfrac12$, the principal logarithm satisfies
\[
\log E_2(v)=\log(1-v)+v+\frac{v^2}{2}
=-\sum_{n\ge3}\frac{v^n}{n},
\]
and hence $\abs{\log E_2(v)}\le C\abs{v}^3$.  On a compact set $K\subset\CC$, all but finitely many $\lambda_{\gamma}$ satisfy $\abs{s/\lambda_{\gamma}}\le\tfrac12$ for $s\in K$.  Therefore
\[
\sum_{\gamma}m_{\gamma}
\sup_{s\in K}\left|\log E_2\Bigl(\frac{s}{\lambda_{\gamma}}\Bigr)\right|
<\infty .
\]
This proves locally uniform convergence of the product away from the finitely handled factors, and the zero statement follows from the single zero of $E_2(v)$ at $v=1$.

For the order estimate, the expansion above gives $\log\abs{E_2(v)}\le C\abs{v}^2$ for $\abs{v}\le\tfrac12$.  For $\abs{v}\ge\tfrac12$,
\[
\log\abs{E_2(v)}
=\log\abs{1-v}+\operatorname{Re}v+\frac12\operatorname{Re}(v^2)
\le C'\abs{v}^2,
\]
where the logarithmic term is bounded above by $C''\abs{v}$ on that region.  Combining the two ranges with \eqref{eq:eigenvalue-summability} for $\eta=2$ gives
\[
\log\abs{D_{\theta_1}(s)}
\le C_K+C_0\abs{s}^2\sum_{\gamma}m_{\gamma}\abs{\lambda_{\gamma}}^{-2},
\]
so the order is at most $2$.
\end{proof}

\begin{theorem}[Hadamard normalization]\label{thm:hadamard}
Let $r_0=\ord_{s=0}\Lambda$ and $r_1=\ord_{s=1}\Lambda$, with negative orders at poles.  Define the zero product
\begin{equation}\label{eq:zero-product}
\mathscr P_{\Lambda}(s):=\prod_{\rho\in Z}E_2\Bigl(\frac{s}{\rho}\Bigr)^{m_{\rho}},
\end{equation}
where $m_{\rho}$ is the multiplicity of $\rho$.  There exist constants $a,b,c\in\CC$ such that
\begin{equation}\label{eq:hadamard-normalization}
\Lambda(s)=e^{a+bs+cs^2}s^{r_0}(s-1)^{r_1}
\mathscr P_{\Lambda}(s).
\end{equation}
The logarithmic derivative satisfies
\begin{equation}\label{eq:log-derivative}
Q(s)=b+2cs+\frac{r_0}{s}+\frac{r_1}{s-1}
+\sum_{\rho\in Z}m_{\rho}
\left[\frac1{s-\rho}+\frac1{\rho}+\frac{s}{\rho^2}\right].
\end{equation}
Near $s=0$, the zero sum has the absolutely convergent expansion
\begin{equation}\label{eq:moment-expansion}
\sum_{\rho\in Z}m_{\rho}
\left[\frac1{s-\rho}+\frac1{\rho}+\frac{s}{\rho^2}\right]
=-\sum_{n\ge2}s^nM_{n+1},
\qquad
M_k:=\sum_{\rho\in Z}m_{\rho}\rho^{-k}.
\end{equation}
In particular,
\begin{equation}\label{eq:b-c-determination}
b=\mathscr R(0),
\qquad
2c=\mathscr R'(0),
\end{equation}
where $\mathscr R$ is the holomorphic function obtained by subtracting from $Q$ its two polar terms and the zero sum in \eqref{eq:log-derivative}.
\end{theorem}

\begin{proof}
Write $r_0^+=\max(r_0,0)$, $r_0^-=\max(-r_0,0)$, and define $r_1^+,r_1^-$ analogously.  The function
\[
F(s):=s^{r_0^-}(s-1)^{r_1^-}\Lambda(s)
\]
is entire of order $1$.  Its zeros at $0$ and $1$ have orders $r_0^+$ and $r_1^+$, and its remaining zeros are precisely those in $Z$.  Since \eqref{eq:eigenvalue-summability} gives $\sum_{\rho}m_{\rho}\abs{\rho}^{-2}<\infty$, Hadamard's factorization theorem \cite{Hadamard,Boas,Levin} yields $\alpha,\beta\in\CC$ such that
\[
F(s)=e^{\alpha+\beta s}s^{r_0^+}(s-1)^{r_1^+}
\prod_{\rho\in Z}E_1\Bigl(\frac{s}{\rho}\Bigr)^{m_{\rho}},
\qquad E_1(v)=(1-v)e^v.
\]
Dividing by $s^{r_0^-}(s-1)^{r_1^-}$ gives
\[
\Lambda(s)=e^{\alpha+\beta s}s^{r_0}(s-1)^{r_1}
\prod_{\rho\in Z}E_1\Bigl(\frac{s}{\rho}\Bigr)^{m_{\rho}}.
\]
Now $E_2(v)=E_1(v)e^{v^2/2}$ and $\sum_{\rho}m_{\rho}\rho^{-2}$ converges absolutely.  Consequently,
\[
\prod_{\rho}E_1\Bigl(\frac{s}{\rho}\Bigr)^{m_{\rho}}
=\mathscr P_{\Lambda}(s)
\exp\!\left(-\frac{s^2}{2}\sum_{\rho}m_{\rho}\rho^{-2}\right),
\]
which proves \eqref{eq:hadamard-normalization} with
\[
a=\alpha,
\qquad b=\beta,
\qquad c=-\frac12\sum_{\rho}m_{\rho}\rho^{-2}.
\]

Termwise differentiation is locally uniform away from the zeros because the canonical product converges locally uniformly.  The identity
\[
\frac{\dd}{\dd s}\log E_2\Bigl(\frac{s}{\rho}\Bigr)
=\frac1{s-\rho}+\frac1{\rho}+\frac{s}{\rho^2}
\]
then proves \eqref{eq:log-derivative}.  For $\abs{s}<\inf_{\rho}\abs{\rho}$, expansion of $(s-\rho)^{-1}$ gives
\[
\frac1{s-\rho}+\frac1{\rho}+\frac{s}{\rho^2}
=-\sum_{n\ge2}\frac{s^n}{\rho^{n+1}}.
\]
Lemma~\ref{lem:counting} proves absolute convergence of $M_{n+1}$ for every $n\ge2$, so \eqref{eq:moment-expansion} follows.  The right-hand side of \eqref{eq:log-derivative}, after removal of the polar terms and the zero sum, is $b+2cs$; evaluation at $0$ and differentiation at $0$ give \eqref{eq:b-c-determination}.
\end{proof}

\begin{remark}[Nonuniqueness of the multiplicative normalization]\label{rem:multiplicative-normalization}
Replacing $\Lambda$ by $\kappa\Lambda$ with $\kappa\in\CC^{\times}$ leaves $Q$ and the functional equation $\Lambda(s)=\varepsilon\Lambda(1-s)$ unchanged, while replacing $a$ by $a+\log\kappa$ in \eqref{eq:hadamard-normalization}.  Thus $Q$ determines $b$ and $c$ through \eqref{eq:b-c-determination}, but it cannot determine $e^a$.  The functional equation does not remove this scalar ambiguity.
\end{remark}

\begin{proposition}[Euler-product compatibility]\label{prop:euler-compatibility}
For $\operatorname{Re}s>1$,
\begin{equation}\label{eq:euler-log-derivative}
\frac{A'}{A}(s)-\sum_{p,m}(\log p)c_{p,m}p^{-ms}
=b+2cs+\frac{r_0}{s}+\frac{r_1}{s-1}
+\sum_{\rho\in Z}m_{\rho}
\left[\frac1{s-\rho}+\frac1{\rho}+\frac{s}{\rho^2}\right].
\end{equation}
\end{proposition}

\begin{proof}
Logarithmic differentiation of Definition~\ref{def:admissible}(iii) identifies the left-hand side with $Q(s)$ in $\operatorname{Re}s>1$.  Theorem~\ref{thm:hadamard} identifies the right-hand side with the same function.
\end{proof}

\begin{lemma}[Invariance under the \texorpdfstring{$2\pi$}{2 pi} scaling]\label{lem:scaling}
For every $\alpha>0$,
\begin{equation}\label{eq:determinant-scaling}
\operatorname*{det}_{\infty}\bigl(\alpha(s-\theta_1)\bigr)
=D_{\theta_1}(s).
\end{equation}
In particular, the determinant with argument $(2\pi)^{-1}(s-\theta_1)$ is exactly $D_{\theta_1}(s)$, without an additional normalization factor.
\end{lemma}

\begin{proof}
The operator $\alpha\theta_1$ has eigenvalues $\alpha\lambda_{\gamma}$, and its determinant is evaluated at $\alpha s$.  By definition~\eqref{eq:canonical-determinant},
\[
\operatorname*{det}_{\infty}\bigl(\alpha(s-\theta_1)\bigr)
=\prod_{\gamma}E_2\!\left(
\frac{\alpha s}{\alpha\lambda_{\gamma}}\right)^{m_{\gamma}}
=\prod_{\gamma}E_2\!\left(\frac{s}{\lambda_{\gamma}}\right)^{m_{\gamma}}
=D_{\theta_1}(s).
\]
The case $\alpha=(2\pi)^{-1}$ gives the second assertion.
\end{proof}

\begin{theorem}[Determinant identity]\label{thm:det-identity}
With $d=1$, retain only the middle summand $\cH[1]$ and set the degree-zero and degree-two determinants equal to $1$.  Then
\begin{equation}\label{eq:middle-determinant}
D_{\theta_1}(s)=\mathscr P_{\Lambda}(s)
\end{equation}
and
\begin{equation}\label{eq:alternating-determinant}
\Lambda(s)=e^{a+bs+cs^2}s^{r_0}(s-1)^{r_1}
\prod_{\nu=0}^{2}
\operatorname*{det}_{\infty}(s-\theta_{\nu})^{(-1)^{\nu+1}}.
\end{equation}
Under $(H)$, all zeros of $D_{\theta_1}$ lie on $\operatorname{Re}s=\tfrac12$.
\end{theorem}

\begin{proof}
The map $\rho\mapsto1-\rho$ is a multiplicity-preserving permutation of $Z$ by \eqref{eq:functional-equation}.  Since $\lambda_{\gamma_{\rho}}=1-\rho$, substitution in the product gives
\[
D_{\theta_1}(s)
=\prod_{\rho\in Z}E_2\Bigl(\frac{s}{1-\rho}\Bigr)^{m_{\rho}}
=\prod_{\rho\in Z}E_2\Bigl(\frac{s}{\rho}\Bigr)^{m_{\rho}}
=\mathscr P_{\Lambda}(s).
\]
Only $\nu=1$ contributes to the alternating product, and its exponent is $(-1)^{2}=1$.  Thus \eqref{eq:alternating-determinant} follows from \eqref{eq:hadamard-normalization}.  Under $(H)$, $\rho=\tfrac12+i\gamma$ with real $\gamma$, so $\lambda_{\gamma}=\tfrac12-i\gamma$ also lies on the critical line.
\end{proof}

\section{The Newton form of the explicit formula}\label{sec:newton}

Throughout this section, $(H)$ is assumed.  Distributions are taken on the test space $C_c^{\infty}(\RR)$ unless temperedness is stated separately.

\begin{definition}[Zero measure and explicit-formula distributions]\label{def:newton-distributions}
Define the atomic zero measure and its Fourier transform by
\begin{equation}\label{eq:zero-measure}
\mu:=\sum_{\gamma\in\Ga}m_{\gamma}\delta_{\gamma},
\qquad
\widehat\mu(x):=\sum_{\gamma\in\Ga}m_{\gamma}e^{-i\gamma x}.
\end{equation}
The second expression is initially interpreted distributionally.  Define the pole function
\begin{equation}\label{eq:pole-distribution}
P(x):=-\sum_{s_0\in\{0,1\}}\ord_{s_0}(\Lambda)
 e^{-(s_0-1/2)x},
\end{equation}
the archimedean distribution
\begin{equation}\label{eq:arch-distribution}
W_{\infty}(x):=\frac1{2\pi}\int_{\RR}\Omega(t)e^{-ixt}\dd t
\end{equation}
in the Fourier--distribution sense, and the prime-power distribution
\begin{equation}\label{eq:prime-distribution}
D:=\sum_{p,m\ge1}w_{p,m}
(\delta_{m\log p}+\delta_{-m\log p}).
\end{equation}
Finally, put
\begin{equation}\label{eq:K-definition}
K:=P+W_{\infty}-D.
\end{equation}
\end{definition}

Condition (v) of Definition~\ref{def:admissible} makes $\Omega$ a tempered function of at most logarithmic growth, so $W_\infty$ is well-defined as a tempered distribution.  The prime powers $p^m$ have no finite accumulation point, so $D$ is a locally finite atomic distribution.  For the completed Riemann zeta function, \eqref{eq:pole-distribution} gives $P(x)=2\cosh(x/2)$.

\begin{definition}[Newton potential]\label{def:newton-potential}
Define
\begin{equation}\label{eq:newton-potential}
H(x):=\sum_{\gamma\in\Ga}m_{\gamma}
\frac{1-\cos(\gamma x)}{\gamma^2}.
\end{equation}
The sum runs over all ordinates, including both $\gamma$ and $-\gamma$.
\end{definition}

\begin{lemma}[Regularity of the Newton potential]\label{lem:newton-regularity}
The series \eqref{eq:newton-potential} converges absolutely and uniformly on $\RR$.  The function $H$ is bounded, even, continuous, real-valued, and satisfies $H(0)=0$ and
\begin{equation}\label{eq:H-bound}
0\le H(x)\le2\sum_{\gamma\in\Ga}\frac{m_{\gamma}}{\gamma^2}<\infty .
\end{equation}
In particular, $H$ and $H''$ are tempered distributions.
\end{lemma}

\begin{proof}
The inequalities $0\le1-\cos u\le2$ and Lemma~\ref{lem:counting} give
\[
\sum_{\gamma}m_{\gamma}
\left|\frac{1-\cos(\gamma x)}{\gamma^2}\right|
\le2\sum_{\gamma}\frac{m_{\gamma}}{\gamma^2}<\infty .
\]
This proves absolute uniform convergence, boundedness, continuity, and \eqref{eq:H-bound}.  Each summand is even and real for real $\gamma$ and $x$, so $H$ has the same properties.  Every summand vanishes at $x=0$.  A bounded continuous function is tempered, and distributional differentiation preserves temperedness.
\end{proof}

\begin{theorem}[Poisson--Newton identities]\label{thm:newton}
The following identities hold.
\begin{enumerate}[label=(\roman*)]
\item In $\mathcal D'(\RR)$,
\begin{equation}\label{eq:H-second-derivative}
H''=\widehat\mu=K.
\end{equation}
\item For $\operatorname{Re}z>0$,
\begin{equation}\label{eq:newton-laplace}
z^2\int_0^{\infty}e^{-zx}H(x)\dd x
=\sum_{\gamma\in\Ga}\frac{m_{\gamma}z}{z^2+\gamma^2}
=\sum_{\rho\in Z}\frac{m_{\rho}}{\tfrac12+z-\rho},
\end{equation}
where the last sum is evaluated by pairing the zeros $\rho$ and $1-\rho$.
\item For $\varphi\in C_c^{\infty}(\RR^2)$,
\begin{equation}\label{eq:newton-two-variable}
\langle K(y-x),\varphi(x,y)\rangle
=-\int_{\RR^2}H(y-x)\partial_x\partial_y\varphi(x,y)\dd x\dd y .
\end{equation}
Equivalently, $K(y-x)=-\partial_x\partial_yH(y-x)$.
\item If $[a,b]$ and $[c,d]$ are bounded intervals, smooth approximation of their indicator functions gives the rectangle formula
\begin{equation}\label{eq:rectangle-formula}
\int_a^b\int_c^dK(y-x)\dd y\dd x
=H(a-d)-H(a-c)-H(b-d)+H(b-c),
\end{equation}
where the left-hand side is defined by that smooth approximation.
\end{enumerate}
\end{theorem}

\begin{proof}
For $\varphi\in C_c^{\infty}(\RR)$, the definition of distributional differentiation gives
\[
\langle H'',\varphi\rangle
=\int_{\RR}H(x)\varphi''(x)\dd x
=\sum_{\gamma}\frac{m_{\gamma}}{\gamma^2}
\int_{\RR}(1-\cos\gamma x)\varphi''(x)\dd x .
\]
The interchange of sum and integral is justified by dominated convergence: on the compact support of $\varphi$,
\[
\abs{1-\cos\gamma x}\le\min\{2,\gamma^2x^2/2\},
\]
so the resulting majorant is summable by Lemma~\ref{lem:counting}.  Two integrations by parts, with all boundary terms vanishing, give
\[
\int_{\RR}(1-\cos\gamma x)\varphi''(x)\dd x
=\gamma^2\int_{\RR}\cos(\gamma x)\varphi(x)\dd x .
\]
Consequently,
\[
\langle H'',\varphi\rangle
=\sum_{\gamma}m_{\gamma}\int_{\RR}\cos(\gamma x)\varphi(x)\dd x ,
\]
which is the distributional identity $H''=\sum_{\gamma}m_{\gamma}\cos(\gamma x)$.  By \eqref{eq:zero-symmetry}, the sine terms in $\widehat\mu$ cancel:
\[
\widehat\mu(x)
=\sum_{\gamma}m_{\gamma}\cos(\gamma x)
-i\sum_{\gamma}m_{\gamma}\sin(\gamma x)
=\sum_{\gamma}m_{\gamma}\cos(\gamma x).
\]
Thus $H''=\widehat\mu$ with coefficient $1$.

It remains to identify $\widehat\mu$ with $K$.  Pairing with $f\in C_c^{\infty}(\RR)$ gives
\[
\langle\widehat\mu,f\rangle
=\sum_{\gamma}m_{\gamma}\widehat f(\gamma).
\]
The pole term satisfies
\[
\begin{aligned}
\langle P,f\rangle
&=-\sum_{s_0}\ord_{s_0}(\Lambda)
\int_{\RR}e^{-(s_0-1/2)x}f(x)\dd x\\
&=-\sum_{s_0}\ord_{s_0}(\Lambda)
\widehat f\!\left(-i\Bigl(s_0-\frac12\Bigr)\right).
\end{aligned}
\]
Fubini's theorem for the archimedean term and the definition of $D$ give
\[
\langle W_{\infty},f\rangle
=\frac1{2\pi}\int_{\RR}\Omega(t)\widehat f(t)\dd t
\]
and
\[
\langle D,f\rangle
=\sum_{p,m}w_{p,m}[f(m\log p)+f(-m\log p)].
\]
Lemma~\ref{lem:explicit} therefore yields $\langle\widehat\mu,f\rangle=\langle K,f\rangle$, proving (i).

For (ii), direct integration gives
\[
\int_0^{\infty}e^{-zx}(1-\cos\gamma x)\dd x
=\frac1z-\frac{z}{z^2+\gamma^2}
=\frac{\gamma^2}{z(z^2+\gamma^2)}.
\]
After division by $\gamma^2$, summation is justified by \eqref{eq:H-bound} and Fubini's theorem.  Multiplication by $z^2$ proves the first equality in \eqref{eq:newton-laplace}.  For a pair $\gamma,-\gamma$ of multiplicity $m_{\gamma}$,
\[
\frac{m_{\gamma}z}{z^2+\gamma^2}
+\frac{m_{\gamma}z}{z^2+\gamma^2}
=\frac{m_{\gamma}}{z-i\gamma}
+\frac{m_{\gamma}}{z+i\gamma}.
\]
If $\rho=\tfrac12+i\gamma$, then $1-\rho=\tfrac12-i\gamma$ and these denominators are $\tfrac12+z-\rho$ and $\tfrac12+z-(1-\rho)$.  Summing over all such pairs proves the second equality.

For (iii), translation of the one-variable identity $H''=K$ gives $K(y-x)=H''(y-x)$.  The chain rule yields
\[
\partial_x\partial_yH(y-x)
=\partial_xH'(y-x)=-H''(y-x),
\]
and hence $K(y-x)=-\partial_x\partial_yH(y-x)$.  Pairing this identity with $\varphi$ and moving the two distributional derivatives onto $\varphi$ gives \eqref{eq:newton-two-variable}.

For (iv), choose smooth functions $\chi_{a,b}^{\eta}$ and $\chi_{c,d}^{\eta}$ converging to the two interval indicators with uniformly bounded support and bounded variation.  Substitution into \eqref{eq:newton-two-variable}, followed by integration by parts in each variable and the limit $\eta\to0$, gives
\[
-H(d-b)+H(d-a)+H(c-b)-H(c-a).
\]
Evenness of $H$ transforms this expression into the right-hand side of \eqref{eq:rectangle-formula}.
\end{proof}

\begin{corollary}[Relation to the logarithmic derivative]\label{cor:newton-log-derivative}
For $\operatorname{Re}z>0$ and $s=\tfrac12+z$,
\begin{equation}\label{eq:newton-Q-relation}
\begin{aligned}
z^2\int_0^{\infty}e^{-zx}H(x)\dd x
={}&Q(s)-b-2cs-\frac{r_0}{s}-\frac{r_1}{s-1}\\
&-\sum_{\rho\in Z}m_{\rho}\left(\frac1\rho+\frac{s}{\rho^2}\right),
\end{aligned}
\end{equation}
where the last sum is evaluated by the same $\rho\leftrightarrow1-\rho$ pairing as in Theorem~\ref{thm:newton}(ii).
\end{corollary}

\begin{proof}
Equation~\eqref{eq:log-derivative} expresses the paired raw zero sum $\sum_{\rho}m_{\rho}(s-\rho)^{-1}$ as $Q(s)$ minus its polar, exponential, and canonical counterterms.  Theorem~\ref{thm:newton}(ii) identifies that raw zero sum with the Laplace expression.  Rearrangement gives \eqref{eq:newton-Q-relation}.
\end{proof}

\section{Algebraic comparison of two-term complexes}\label{sec:derived}

\begin{definition}[Finite-support coefficients]\label{def:derived-coefficients}
Let
\[
\cR:=\CC^{(\cI)}=\bigoplus_{\gamma,j}\CC e_{\gamma,j}
\]
be the finite-support spectral module.  For a formal variable $w$, write $\cR[w]$ and $\cR[w,w^{-1}]$ for the corresponding polynomial and Laurent-polynomial modules.  The operators $\Theta$ and $U_t$ act coefficientwise.  Fix a prime $p$ and define
\[
F:=U_{\log p}=e^{(\log p)\Theta},
\qquad
(Fx)_{\gamma,j}=p^{-i\gamma}x_{\gamma,j}.
\]
Because $0\notin\Ga$, both $\Theta$ and $F$ are invertible multipliers on $\cR$, and their inverses extend coefficientwise to the polynomial modules.
\end{definition}

\begin{definition}[Four two-term complexes]\label{def:four-complexes}
Define the following complexes.
\begin{enumerate}[label=(\roman*)]
\item The pencil complex, in degrees $0,1$:
\[
\mathcal C_1^\bullet:=
[\cR[w]\xrightarrow{\Theta-w}\cR[w]].
\]
\item The paired recurrence complex, in degrees $0,1$:
\[
\mathcal C_2^\bullet:=
[\cR[w]\oplus\cR[w]\xrightarrow{d_2}\cR[w]\oplus\cR[w]],
\qquad
d_2(f,g)=((\Theta-w)f,g).
\]
\item The Laurent recurrence complex, in degrees $1,2$:
\[
\mathcal C_3^\bullet:=
[\cB\xrightarrow{1-wF}\cB],
\qquad \cB:=\cR[w,w^{-1}].
\]
\item The completed group-cohomology complex, in degrees $1,2$:
\[
\mathcal C_4^\bullet:=
\Hom_{\ZZ[\ZZ]}\!\left(
[\ZZ[\ZZ]\xrightarrow{1-g}\ZZ[\ZZ]],\cB
\right),
\]
where the generator $g$ acts on $\cB$ by $wF$.
\end{enumerate}
The group action on $\varphi^{t*}$ is coefficientwise, with $w$ held fixed.
\end{definition}

\begin{lemma}[Telescoping cokernels]\label{lem:telescoping}
Let $\varphi$ be an invertible multiplier on $\cR$.  The maps
\[
\delta_\varphi:=\varphi-w:\cR[w]\to\cR[w],
\qquad
\delta'_\varphi:=1-w\varphi:\cR[w,w^{-1}]\to\cR[w,w^{-1}]
\]
are injective.  Moreover,
\begin{equation}\label{eq:epsilon-polynomial}
\varepsilon_\varphi\Bigl(\sum_{n\ge0}x_nw^n\Bigr):=\sum_{n\ge0}\varphi^nx_n
\end{equation}
induces an isomorphism
\[
\cR[w]/(\varphi-w)\cR[w]\cong\cR,
\]
and
\begin{equation}\label{eq:epsilon-laurent}
\varepsilon_{\varphi^{-1}}\Bigl(\sum_{n\in\ZZ}x_nw^n\Bigr)
:=\sum_{n\in\ZZ}\varphi^{-n}x_n
\end{equation}
induces an isomorphism
\[
\cR[w,w^{-1}]/(1-w\varphi)\cR[w,w^{-1}]\cong\cR .
\]
Both sums are finite by the definition of the coefficient modules.
\end{lemma}

\begin{proof}
If $x=\sum_{n=0}^{N}x_nw^n$ and $x_N\neq0$, then the coefficient of $w^{N+1}$ in $(\varphi-w)x$ is $-x_N$.  Thus $\delta_\varphi x=0$ implies $x=0$.  Direct computation gives
\[
\varepsilon_\varphi((\varphi-w)x)
=\sum_{n\ge0}\varphi^{n+1}x_n-\sum_{n\ge0}\varphi^{n+1}x_n=0.
\]
Since $\varepsilon_\varphi(x_0)=x_0$, the induced map is surjective.

To identify its kernel, suppose $\varepsilon_\varphi(x)=0$ and define
\begin{equation}\label{eq:telescoping-primitive}
y:=-\sum_{n=1}^{N}
\left(\sum_{k=n}^{N}\varphi^{k-n}x_k\right)w^{n-1}.
\end{equation}
Write $y=\sum_{n\ge0}y_nw^n$, with $y_{-1}=0$.  The coefficient of $w^n$ in $(\varphi-w)y$ is $\varphi y_n-y_{n-1}$.  For $n=0$, the condition $\sum_{k=0}^{N}\varphi^kx_k=0$ gives $\varphi y_0=x_0$.  For $1\le n\le N$, the two sums telescope to $x_n$, and the coefficient of $w^{N+1}$ is $-y_N=0$.  Therefore $(\varphi-w)y=x$, so $\ker\varepsilon_\varphi=\operatorname{im}\delta_\varphi$.  This proves the polynomial assertion.

For the Laurent assertion,
\[
1-w\varphi=\varphi(\varphi^{-1}-w).
\]
Multiplication by $\varphi$ is an automorphism, so the image and kernel of $1-w\varphi$ agree with those of $\varphi^{-1}-w$.  Multiplication by a suitable power of $w$ reduces a Laurent polynomial to a polynomial without changing injectivity.  The preceding argument applied with $\varphi^{-1}$ in place of $\varphi$ therefore proves the Laurent assertion, with cokernel map \eqref{eq:epsilon-laurent}.
\end{proof}

\begin{theorem}[Derived comparison]\label{thm:derived}
There are natural quasi-isomorphisms
\begin{equation}\label{eq:derived-zigzag}
\mathcal C_1^\bullet\longrightarrow\cR[-1]\longleftarrow\mathcal C_2^\bullet,
\qquad
\mathcal C_3^\bullet\longrightarrow\cR[-2]\longleftarrow\mathcal C_4^\bullet .
\end{equation}
After the shift $[1]$ on the last two complexes, all four have cohomology concentrated in degree $1$, canonically isomorphic to $\cR$.  The comparison maps commute with the coefficientwise flow $U_t$.
\end{theorem}

\begin{proof}
Lemma~\ref{lem:telescoping} with $\varphi=\Theta$ gives
\[
H^0(\mathcal C_1)=\ker(\Theta-w)=0,
\qquad
H^1(\mathcal C_1)=\operatorname{coker}(\Theta-w)\cong\cR .
\]
The map $\varepsilon_\Theta:\mathcal C_1^\bullet\to\cR[-1]$ is therefore a quasi-isomorphism.

By definition,
\[
\mathcal C_2^\bullet=\mathcal C_1^\bullet\oplus
[\cR[w]\xrightarrow{\operatorname{id}}\cR[w]].
\]
The second complex has zero kernel and zero cokernel, so it is acyclic.  Projection onto $\mathcal C_1$ followed by $\varepsilon_\Theta$ gives the second map in the first zigzag.

For $\mathcal C_3$, Lemma~\ref{lem:telescoping} with $\varphi=F$ gives
\[
H^1(\mathcal C_3)=\ker(1-wF)=0,
\qquad
H^2(\mathcal C_3)\cong\cR
\]
through $\varepsilon_{F^{-1}}$.  This yields the first map in the second zigzag.

Finally, a $\ZZ[\ZZ]$-module homomorphism from the free module $\ZZ[\ZZ]$ to $\cB$ is determined by its value at $1$.  The differential induced by $1-g$ sends the element corresponding to $b\in\cB$ to
\[
b-g\cdot b=(1-wF)b .
\]
Thus $\mathcal C_4^\bullet$ is canonically isomorphic to $\mathcal C_3^\bullet$, and the second arrow in the second zigzag is this identification composed with $\varepsilon_{F^{-1}}$.

Since $(\mathcal C_3[1])^n=\mathcal C_3^{n+1}$ and similarly for $\mathcal C_4$, their cohomology after the shift is $\cR$ in degree $1$.  The operators $\Theta$, $F$, and $U_t$ are all diagonal in the same basis, so they commute.  The evaluation maps \eqref{eq:epsilon-polynomial} and \eqref{eq:epsilon-laurent} therefore commute with $U_t$.
\end{proof}

The Hilbert completion of $\cR$ in the norm \eqref{eq:inner-product} is $\cH$.  Thus the same multiplicity-indexed module underlies the algebraic comparison, the spectral theory, and the canonical determinant.  This statement does not identify $\cR$ with the leafwise de Rham cohomology studied next.

\section{Suspension model and global spectral comparison}\label{sec:global}

Assume $(H)$ throughout this section.  Let $\Ga_{\ZZ}$ be the additive subgroup of $\RR$ generated by $\Ga$, equipped with the discrete topology.  This topology is imposed algebraically; $\Ga_{\ZZ}$ is not asserted to be discrete for the Euclidean topology of $\RR$.

\begin{definition}[Suspension flow]\label{def:suspension}
Let
\[
G:=\widehat{\Ga_{\ZZ}}
\]
be the Pontryagin dual of the discrete abelian group $\Ga_{\ZZ}$.  Then $G$ is compact, and $\widehat G=\Ga_{\ZZ}$.  The character corresponding to $\xi\in\Ga_{\ZZ}$ is denoted $\chi_\xi$.  Define $\iota:\RR\to G$ by
\begin{equation}\label{eq:iota-definition}
\chi_\xi(\iota(u)):=e^{-i\xi u}
\qquad(\xi\in\Ga_{\ZZ}).
\end{equation}
On $X:=\RR\times G$, define the flow
\begin{equation}\label{eq:suspension-flow}
\Phi_u(t,g):=(t+u,g+\iota(u)).
\end{equation}
\end{definition}

For each $u$, the tuple $(e^{-i\xi u})_{\xi}$ defines a character of $\Ga_{\ZZ}$, so \eqref{eq:iota-definition} determines a point of $G$.  Continuity in every character coordinate implies continuity of $\iota$, and
\[
\chi_\xi(\iota(u+v))=e^{-i\xi(u+v)}
=\chi_\xi(\iota(u))\chi_\xi(\iota(v))
\]
proves $\iota(u+v)=\iota(u)+\iota(v)$.

Leafwise-smooth functions on $X$ are continuous in $g$ and smooth in $t$.  The leafwise de Rham complex is
\[
\begin{aligned}
\Omega^0_{\mathrm{leaf}}&=C^{\infty,0}(X),\\
\Omega^1_{\mathrm{leaf}}&=\{a(t,g)\dd t:a\in C^{\infty,0}(X)\},
\qquad
d_{\mathrm{leaf}}f=(\partial_t f)\dd t,
\end{aligned}
\]
with $\Omega^k_{\mathrm{leaf}}=0$ for $k\ge2$.

\begin{lemma}[Flow conjugation and vanishing]\label{lem:leafwise-vanishing}
The map
\begin{equation}\label{eq:flow-conjugation}
\Psi(t,g):=(t,g-\iota(t))
\end{equation}
conjugates $\Phi_u$ to translation in the real coordinate:
\begin{equation}\label{eq:conjugated-flow}
\Psi\circ\Phi_u\circ\Psi^{-1}(t,h)=(t+u,h).
\end{equation}
Consequently,
\begin{equation}\label{eq:leafwise-vanishing}
H^1_{\mathrm{leaf}}(X/\Phi)=0,
\qquad
H^1_{\mathrm{red,leaf}}(X/\Phi)
:=\Omega^1_{\mathrm{leaf}}/
\overline{\operatorname{im}d_{\mathrm{leaf}}}=0 .
\end{equation}
\end{lemma}

\begin{proof}
First, $\Psi^{-1}(t,h)=(t,h+\iota(t))$.  Composition gives
\[
\begin{aligned}
\Psi(\Phi_u(\Psi^{-1}(t,h)))
&=\Psi(\Phi_u(t,h+\iota(t)))\\
&=\Psi(t+u,h+\iota(t)+\iota(u))\\
&=(t+u,h),
\end{aligned}
\]
which proves \eqref{eq:conjugated-flow}.

In the coordinates $(t,h)$, a leafwise $1$-form is $a(t,h)\dd t$.  Define
\begin{equation}\label{eq:leafwise-primitive}
F(t,h):=\int_0^t a(\tau,h)\dd\tau .
\end{equation}
The fundamental theorem of calculus gives $\partial_tF=a$.  For each fixed $t$, continuity of $a$ on the compact set $[0,t]\times G$ gives uniform continuity there; hence $F(t,h_n)\to F(t,h)$ whenever $h_n\to h$.  Smoothness in $t$ follows by differentiating under the integral sign.  Thus $F\in C^{\infty,0}(X)$ and $d_{\mathrm{leaf}}F=a\dd t$.  Since every $1$-form has a primitive and $\Omega^2_{\mathrm{leaf}}=0$, the unreduced first cohomology vanishes.  The image of $d_{\mathrm{leaf}}$ is all of $\Omega^1_{\mathrm{leaf}}$ and is therefore closed in every topology on that space; the reduced quotient also vanishes.
\end{proof}

\begin{definition}[Transverse unitary representation]\label{def:transverse-representation}
Let $\mathcal A^0$ be the space of measurable functions on $X$ independent of the leaf coordinate $t$.  It is identified with $L^2(G)$ for normalized Haar measure and is equipped with the corresponding $L^2$-norm, rather than with a product-measure norm on the infinite-volume space $X$.  Define
\[
(V_u f)(g):=f(g+\iota(u)),
\qquad f\in L^2(G).
\]
The zero-isotypical coefficient system is defined by
\begin{equation}\label{eq:coefficient-system}
\mathcal E_\xi:=
\begin{cases}
\CC^{m_\xi},&\xi\in\Ga,\\
0,&\xi\in\Ga_{\ZZ}\setminus\Ga,
\end{cases}
\qquad
\cH_G:=\bigoplus_{\xi\in\Ga_{\ZZ}}
(\mathcal E_\xi\otimes\CC\chi_\xi).
\end{equation}
The representation $V_u$ acts on the character factor $\chi_\xi$.
\end{definition}

\begin{lemma}[Character decomposition]\label{lem:character-decomposition}
The family $(V_u)$ is a strongly continuous unitary representation on $L^2(G)$.  The characters $\{\chi_\xi:\xi\in\Ga_{\ZZ}\}$ form an orthonormal basis, and
\begin{equation}\label{eq:character-action}
V_u\chi_\xi=e^{-i\xi u}\chi_\xi .
\end{equation}
The generator $\Theta_G$ of $V_u$ is skew-adjoint and satisfies
\begin{equation}\label{eq:character-generator}
\Theta_G\chi_\xi=-i\xi\chi_\xi .
\end{equation}
The algebraic span of the characters is a core.
\end{lemma}

\begin{proof}
Haar measure is invariant under translation, so each $V_u$ is unitary.  Strong continuity follows from continuity of translation on $L^2(G)$.  Pontryagin duality for compact abelian groups gives the orthonormal character basis \cite{Dixmier}.  Equation~\eqref{eq:character-action} is \eqref{eq:iota-definition}, and differentiation at $u=0$ gives \eqref{eq:character-generator}.  Stone's theorem implies skew-adjointness.  The character basis consists of eigenvectors, and finite character truncations converge in graph norm on the natural domain, exactly as in Theorem~\ref{thm:spectrum}; hence the algebraic character span is a core.
\end{proof}

\begin{theorem}[Global spectral comparison]\label{thm:global-comparison}
There is a canonical unitary isomorphism
\begin{equation}\label{eq:global-unitary}
\Upsilon:\cH\longrightarrow\cH_G,
\qquad
e_{\gamma,j}\longmapsto u_{\gamma,j}\otimes\chi_\gamma,
\end{equation}
where $(u_{\gamma,j})_{j=1}^{m_\gamma}$ is the standard basis of $\mathcal E_\gamma=\CC^{m_\gamma}$.  It satisfies
\begin{equation}\label{eq:global-intertwining}
\Upsilon U_t=V_t\Upsilon,
\qquad
\Upsilon\Theta=\Theta_G\Upsilon
\end{equation}
on the corresponding domains.  In $\cH_G$, the character $\chi_\gamma$ has multiplicity exactly $m_\gamma$.

In contrast, the first reduced leafwise de Rham cohomology of $X/\Phi$ vanishes by Lemma~\ref{lem:leafwise-vanishing}.  The isomorphism \eqref{eq:global-unitary} concerns the transverse unitary representation, not the leafwise de Rham complex.
\end{theorem}

\begin{proof}
By \eqref{eq:coefficient-system}, the vectors $u_{\gamma,j}\otimes\chi_\gamma$ form an orthonormal basis of $\cH_G$.  Since the vectors $e_{\gamma,j}$ form an orthonormal basis of $\cH$, \eqref{eq:global-unitary} extends by linearity to a unitary isomorphism.  Lemma~\ref{lem:character-decomposition} gives
\[
V_t\Upsilon(e_{\gamma,j})
=e^{-i\gamma t}(u_{\gamma,j}\otimes\chi_\gamma)
=\Upsilon(U_te_{\gamma,j}).
\]
Equality on the orthonormal basis implies equality on $\cH$.  Differentiation at $t=0$ gives the generator identity on finite-support vectors; extension to the graph-norm domains follows because finite-support vectors and finite character combinations are cores.  The multiplicity assertion follows directly from $\dim\mathcal E_\gamma=m_\gamma$.  The final distinction is Lemma~\ref{lem:leafwise-vanishing}.
\end{proof}

\begin{corollary}[Direct-integral form]\label{cor:direct-integral}
Let $\nu$ be counting measure on $\cI$.  Then
\begin{equation}\label{eq:direct-integral}
\cH=\int_{\cI}^{\oplus}\CC\dd\nu(\gamma,j),
\qquad
\Theta=\int_{\cI}^{\oplus}(-i\gamma)\dd\nu(\gamma,j).
\end{equation}
The associated scalar zero measure is $\mu=\sum_{\gamma}m_\gamma\delta_\gamma$.
\end{corollary}

\begin{proof}
The direct integral over a counting measure is $\ell^2(\cI)$, with square-integrable fields corresponding to square-summable coordinate families.  The fibre operator $-i\gamma$ is constant on the $m_\gamma$ copies indexed by $j$.  This gives \eqref{eq:direct-integral}, and grouping the copies by $\gamma$ gives $\mu$.
\end{proof}

\section{Equivalent forms of the critical-line hypothesis}\label{sec:equivalence}

The carrier $\cH$ and the diagonal formulas for $\Theta$ and $U_t$ can be defined without assuming $(H)$; in that case the ordinates $\gamma$ are complex.  The next result shows that the principal analytic properties used above are equivalent to $(H)$ rather than independent consequences of the construction.

\begin{corollary}[Spectral equivalences]\label{cor:equivalence}
The following assertions are equivalent:
\begin{enumerate}[label=(\roman*)]
\item every nontrivial zero of $\Lambda$ lies on $\operatorname{Re}s=\tfrac12$;
\item $\Ga\subset\RR$;
\item $\Theta^*=-\Theta$ on $D(\Theta)$;
\item $U_t$ is unitary for one $t\neq0$, equivalently for every $t\in\RR$;
\item $\Spec(\theta_1-\tfrac12)\subset i\RR$;
\item $F_z(t)=\langle U_tz,z\rangle$ is positive definite for every $z\in\cH$.
\end{enumerate}
\end{corollary}

\begin{proof}
Equation~\eqref{eq:gamma-definition} gives $\rho=\tfrac12+i\gamma_\rho$.  Writing $\gamma_\rho=a+ib$ with $a,b\in\RR$ gives $\rho=\tfrac12-b+ia$, so $\operatorname{Re}\rho=\tfrac12$ if and only if $b=0$.  This proves (i)$\Leftrightarrow$(ii).

The implication (ii)$\Rightarrow$(iii) is Theorem~\ref{thm:spectrum}.  Conversely, the adjoint of the diagonal entry $-i\gamma$ is $i\overline\gamma$.  Skew-adjointness requires
\[
i\overline\gamma=-(-i\gamma)=i\gamma,
\]
so $\overline\gamma=\gamma$ for every $\gamma$, proving (iii)$\Rightarrow$(ii).

Theorem~\ref{thm:stone} gives (ii)$\Rightarrow$(iv) for every $t$.  Conversely, if $U_t$ is unitary for one $t\neq0$, evaluation on $e_{\gamma,j}$ gives
\[
1=\|U_te_{\gamma,j}\|^2
=\abs{e^{-i\gamma t}}^2=e^{2t\operatorname{Im}\gamma}.
\]
Thus $2t\operatorname{Im}\gamma=0$, and $t\neq0$ implies $\operatorname{Im}\gamma=0$.  This proves (iv)$\Rightarrow$(ii).

Since $\theta_1-\tfrac12=\Theta$, (iii) implies (v) by the spectral mapping for the diagonal operator.  Conversely, $-i\gamma\in\Spec(\Theta)$ for every $\gamma$; if this spectrum is contained in $i\RR$, then $\gamma\in\RR$.  Hence (v)$\Leftrightarrow$(ii).

Theorem~\ref{thm:bochner} gives (ii)$\Rightarrow$(vi).  Conversely, take $z=e_{\gamma,j}$, for which $F_z(t)=e^{-i\gamma t}$.  A positive-definite function satisfies $\abs{F_z(t)}\le F_z(0)=1$ for every $t$.  Therefore
\[
e^{t\operatorname{Im}\gamma}\le1
\qquad\text{for every }t\in\RR.
\]
Taking $t\to+\infty$ forces $\operatorname{Im}\gamma\le0$, while taking $t\to-\infty$ forces $\operatorname{Im}\gamma\ge0$.  Thus $\gamma$ is real, proving (vi)$\Rightarrow$(ii).
\end{proof}

\begin{remark}[Scope of the construction]\label{rem:scope}
Corollary~\ref{cor:equivalence} shows that skew-adjointness is not obtained independently of the critical-line hypothesis: the zero-built diagonal model encodes that hypothesis through the reality of its entries.  An unconditional proof along Deninger's program would require an arithmetic carrier and a positivity or skew-adjointness argument not based on the prior assumption $\Ga\subset\RR$.  The construction in this paper supplies neither such an arithmetic carrier nor a cohomology theory on $\operatorname{Spec}\ZZ$.
\end{remark}

\end{document}